\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{7f87605b5d2c0855d477e3330f88ddb4a0321870bb9a399afe3ca1f5c9f80975}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\cb}[1]{\{0,1\}^{#1}}
\newcommand{\Cu}{\mathrm C}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\Zpe}{(\Z/p^e\Z)^m}

\title{Morphisms into finite $k$-step nilspaces of $p$-power order are functions of polynomial maps}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Morphisms into finite $k$-step nilspaces of $p$-power order}

\hypersetup{
  pdftitle={Morphisms into finite k-step nilspaces of p-power order are functions of polynomial maps},
  pdfauthor={Yifeng Li},
  pdfsubject={Let p be a prime and X a k-step nilspace of order p\textasciicircum r at most N. For every abelian group Z, every morphism from the degree-one cube structure of Z to X is h o g with a morphism g into the degree-D cube structure of (Z/p\textasciicircum e)\textasciicircum m and an arbitrary map h, where m, e and D are bounded in terms of p, k and N. For Z = F\_p\textasciicircum n one can take g of degree k, with m and e still bounded in terms of p, k and N. Both statements are proved in Lean 4.},
  pdfkeywords={nilspaces, cubes, polynomial maps, higher-order Fourier analysis, finite abelian p-groups, formal verification}
}

\setlist[enumerate]{label=(\roman*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $p$ be a prime and $X$ a $k$-step nilspace of order $p^r\le N$. For every abelian group $Z$,
every morphism from the degree-one cube structure of $Z$ to $X$ is $h\circ g$ with a morphism $g$
into the degree-$D$ cube structure of $\Zpe$ and an arbitrary map $h$, where $m$, $e$ and $D$ are
bounded in terms of $p$, $k$ and $N$. For $Z=\F_p^n$ one can take $g$ of degree $k$, with $m$ and
$e$ still bounded in terms of $p$, $k$ and $N$. Both statements are proved in Lean~4.
\end{abstract}


This note registers the two theorems of batch \texttt{B0075} of \cite{clarelab2026math}. They
represent every morphism from an abelian group into a finite $k$-step nilspace of prime-power order
by a polynomial map into a group $\Zpe$ with $m$ and $e$ bounded in terms of $p$, $k$ and the order,
followed by a map of sets. Each theorem below
states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ let $\cb n$ be the set of maps $\{1,\dots,n\}\to\{0,1\}$, with $\{0,1\}\subseteq\Z$,
and let $\mathbf 1\in\cb n$ be the constant map $1$. A map $\varphi\colon\cb m\to\cb n$ is a
\emph{cube morphism} if there are $A\in\Z^{n\times m}$ and $t\in\Z^n$ with $\varphi(v)=t+Av$ for
all $v\in\cb m$.

\emph{Cube structures.} A \emph{cube structure} on a set $X$ is a family of sets
$\Cu^n(X)$, $n\in\N$, of maps $\cb n\to X$, whose elements are the \emph{$n$-cubes}. If $X$ and $Y$
carry cube structures, a map $f\colon X\to Y$ is a \emph{morphism} if $f\circ c\in\Cu^n(Y)$ for all
$n\in\N$ and $c\in\Cu^n(X)$. For an abelian group $A$ and $k\in\N$, the cube structure $D_k(A)$ on
$A$ has as $n$-cubes the maps
\[
  c(v)=\sum_{S\subseteq\{1,\dots,n\},\ \card S\le k}a_S\prod_{i\in S}v_i,\qquad a_S\in A.
\]

\emph{Nilspaces.} A \emph{nilspace} is a set $X$ with a cube structure such that
\begin{enumerate}
\item $c\circ\varphi\in\Cu^m(X)$ for all $m,n\in\N$, $c\in\Cu^n(X)$ and every cube morphism
  $\varphi\colon\cb m\to\cb n$;
\item every map $\cb 0\to X$ and every map $\cb 1\to X$ is a cube;
\item for every $n\in\N$ and every map $c\colon\cb{n+1}\to X$ such that, for each
  $i\le n+1$, the restriction of $c$ to the face $\{v : v_i=0\}$, read as a map on $\cb n$, is an
  $n$-cube, there is $c'\in\Cu^{n+1}(X)$ with $c'(v)=c(v)$ for all $v\ne\mathbf 1$.
\end{enumerate}
For $k\in\N$ the nilspace $X$ is \emph{$k$-step} if any two $(k+1)$-cubes that agree at every
$v\ne\mathbf 1$ are equal. We write $\F_p^n=(\Z/p\Z)^n$.

\begin{theorem}[Morphisms from abelian groups into finite nilspaces of $p$-power order are functions of polynomial maps of bounded degree]\label{thm:bounded}
Let $p$ be a prime and $k,N\in\N$. There is $D\in\N$ such that for every abelian group $Z$, every
$k$-step nilspace $X$ with $\card X=p^r\le N$ for some $r\in\N$ and every morphism
$\varphi\colon D_1(Z)\to X$ there are $m,e\in\N$ with $m\le D$ and $e\le D$, a morphism
$g\colon D_1(Z)\to D_D\bigl(\Zpe\bigr)$ and a map $h\colon\Zpe\to X$ with $\varphi=h\circ g$.
\end{theorem}

\begin{theorem}[Morphisms from $\F_p^n$ into finite nilspaces of $p$-power order are functions of polynomial maps of degree at most the step]\label{thm:exact}
Let $p$ be a prime and $k,N\in\N$. There is $C\in\N$ such that for every $n\in\N$, every $k$-step
nilspace $X$ with $\card X=p^r\le N$ for some $r\in\N$ and every morphism
$\varphi\colon D_1(\F_p^n)\to X$ there are $m,e\in\N$ with $m\le C$ and $e\le C$, a morphism
$g\colon D_1(\F_p^n)\to D_k\bigl(\Zpe\bigr)$ and a map $h\colon\Zpe\to X$ with $\varphi=h\circ g$.
\end{theorem}

In both theorems only $g$ is a morphism; $h$ is an arbitrary map of sets.

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:bounded}.} For $Z=\Z^n$, \cite[Theorem~6, p.~8]{SzegedyFinite} gives for every
finite $k$-step nilspace $N'$ a factor map $F\to N'$ from a $k$-step free nilspace $F$ such that
every morphism $\Z^n\to N'$ is the composite of a morphism $\Z^n\to F$ with it, and
\cite[Theorem~7, p.~9]{SzegedyFinite} shows that a morphism from a free nilspace to a finite
nilspace of order $n'$ is the composite of the reduction of all coordinates modulo a power
$n'^{\alpha}$ with a map. For $Z=\F_p^n$ and $p$-homogeneous $X$, \cite[Theorem~1.7, p.~6]{CGSChar}
gives a nilspace $Y$ in the class $\mathcal Q_{p,k}$ of products of filtered cyclic $p$-groups
defined there and a fibration $\psi\colon Y\to X$ such that every morphism
$\varphi\colon D_1(\F_p^n)\to X$ equals $\psi\circ g$ for a morphism $g\colon D_1(\F_p^n)\to Y$.
New is the arbitrary abelian group $Z$ in place of $\Z^n$ and $\F_p^n$.

\emph{\Cref{thm:exact}.} \cite[Question~1.6, pp.~3--4]{CGSTorsion} asks, for a finite abelian
$p$-group $Z$ and a sufficiently balanced morphism $\varphi$ from $D_1(Z)$ to a $k$-step finite
$p$-nilspace $X$, whether $\varphi=h\circ g$ for a morphism $g$ into a $k$-step finite abelian group
nilspace of cardinality bounded in terms of $\card X$, $k$ and $p$ and a function $h$. On p.~14 of
the same work a positive answer for elementary abelian $Z$ is derived from
\cite[Theorem~1.7]{CGSChar}, and the proof of Theorem~1.9 on p.~19 answers the question for $k=2$.
New in \cref{thm:exact} are the absence of a balance condition and of $p$-homogeneity of $X$ for
$Z=\F_p^n$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0075} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0075}{\texttt{\rev}}, the commit at which
the batch was last changed. The file \path{batches/B0075/B0075/Statements/Main.lean} defines cube
morphisms as \texttt{B0075.IsCubeMorphism}, cube structures, their morphisms and $D_k(A)$ as
\texttt{B0075.CubeStructure}, \texttt{B0075.CubeStructure.IsMorphism} and
\texttt{B0075.CubeStructure.degree}, nilspaces as \texttt{B0075.Nilspace} and the $k$-step
condition as \texttt{B0075.Nilspace.IsStep}, and the statements of
\cref{thm:bounded,thm:exact} as the propositions
\texttt{B0075.Statements.PolynomialFactorisationOfMorphisms} and
\texttt{B0075.Statements.ExactFactorisationOfMorphisms}, for abelian groups and nilspaces in
arbitrary universes. The file \path{batches/B0075/B0075/Verify.lean} proves them as the theorems
\texttt{B0075.R0161} and \texttt{B0075.R0162} and prints their axioms: each depends on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The batch is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}